\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.5cm]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Ber}{\mathrm{Ber}}
\newcommand{\LG}{\mathrm{LG}}

\title[Site percolation on the square lattice]{Computer-assisted bounds
$0.556921\le p_c\le 0.6463$ for site percolation on the square lattice}
\author{David Niedbala Giraudin}
\address{ORCID 0009-0009-1526-1178}
\date{3 November 2026}

\begin{document}

\begin{abstract}
Let $p_c$ be the critical probability of Bernoulli site percolation on $\Z^2$. We prove
$0.556921\le p_c\le 0.6463$. The previous best rigorous bounds known to us are
$p_c\ge 0.5567$ (Ashton, 2026, extending van den Berg and Ermakov, 1996) and
$p_c\le 0.666894$ (Wierman and Oberly, 2024). The lower bound uses the growth-process comparison
of van den Berg and Ermakov with the exact posterior on the exploration tree. We reduce this posterior
to a scalar interval recursion and explore the tree generation by generation, with a
prescribed order among siblings. This passes the value $0.556788\ldots$ that the same scalar
computation gives when the order is not used, and the value $0.556788090$ reported by Ashton as the
limit of his relaxation. The upper bound uses the substitution method of Wierman,
in two stages with $4\times 4$ regions, from the line graph of $\Z^2$ (site threshold $1/2$) to
$\Z^2$. Both bounds are certified by short pure-Python programs in exact rational and integer
arithmetic.
\end{abstract}

\maketitle

\section{Introduction}

Each vertex of a graph $G$ is open with probability $p$, independently. Let $\theta_G(p)$ be the
probability that a fixed vertex lies in an infinite open cluster, and
$p_c(G)=\sup\{p:\theta_G(p)=0\}$. For $G$ connected and periodic, $p_c(G)$ does not depend on
the fixed vertex. For $p>p_c(G)$ an infinite open cluster exists almost surely, and for $p<p_c(G)$
almost surely none exists. Write $S$ for the square lattice $\Z^2$ with nearest-neighbour edges
and $p_c=p_c(S)$. Numerically $p_c\approx 0.592746$ \cite{Ja15}; its exact value is unknown.

\begin{theorem}\label{thm:main}
$0.556921\le p_c\le 0.6463$.
\end{theorem}

\subsection*{Previous bounds}
Lower bounds: $0.503478$ (T\'oth \cite{To85}), $0.541$ (Menshikov--Pelikh \cite{MP89}),
$0.556$ (van den Berg--Ermakov \cite{BE96}), and $0.5567$ (Ashton \cite{As26}, a computer-assisted
proof posted on 18 October 2026). Ashton keeps the growth process of \cite{BE96} and conditions
on the exact posterior of the exploration tree, using a fixed exploration order. He reports that his cone
relaxation of this posterior saturates at $0.556788090$. Upper bounds: $0.679492$ (Wierman \cite{Wi95},
by the substitution method) and $0.666894$ (Wierman--Oberly \cite{WO24}, by a two-stage
substitution from a self-matching lattice). A poster of Oberly and Wierman \cite{OW24} reports
$0.662869$; we have not found it in published form.

\subsection*{What is new}
For the lower bound (Section~\ref{sec:lower}) we use the same comparison as \cite{BE96,As26}
with two changes. First, the posterior is reduced to one scalar per tree edge, and intervals for
these scalars obey a two-variable recursion (Lemma~\ref{lem:msg}). Second, the exploration
order is chosen adaptively: generation by generation, and among the children of one vertex the
child of the minority type first. The certificate needs only exact rational arithmetic and runs in
under a second. When the order information is not used, the same computation has threshold
$0.5567880904\ldots$, which agrees to ten digits with the value $0.556788090$ of \cite{As26}
(Remark~\ref{rem:fixed}).

For the upper bound (Section~\ref{sec:upper}) we compare the line graph of $\Z^2$ (site
threshold exactly $1/2$, by Kesten's theorem) with an intermediate lattice $H$, and then $H$ with
$S$. Each stage uses $4\times 4$ regions. The partition laws are computed exactly, the symmetry
group of the region is used to reduce their size, and stochastic domination is certified by an
integer maximum flow. As an internal test of the program we also run a $2\times2$ version of the
second stage.

\subsection*{Sources}
We could not consult the articles \cite{BE96}, \cite{Wi95} and \cite{WO24}. For \cite{BE96} we
relied on the public account in \cite{As26}. All arguments used below are therefore proved here,
except the following classical facts, which we cite without having checked them against the
original articles:
\begin{itemize}
\item[(F1)] $p_c(S)+p_c(S^*)\ge 1$, where $S^*$ is $\Z^2$ with nearest-neighbour and diagonal
edges (Fisher \cite{Fi61}; equality holds by Russo \cite{Ru81}).
\item[(F2)] Bond percolation on $\Z^2$ has critical probability $1/2$ (Kesten \cite{Ke80}).
\end{itemize}
We also use the standard fact that the existence of an infinite open cluster is a tail event, so
it has probability $0$ or $1$.

\subsection*{Files}
The two computational statements (Propositions~\ref{prop:lowercheck}
and~\ref{prop:uppercheck}) are certified by the files
\begin{center}
\texttt{anc/verif\_site\_Z2\_minoration\_0556921.py},\qquad
\texttt{anc/verif\_site\_Z2\_majoration\_06463.py}.
\end{center} They use only the Python standard
library. Their outputs are in the corresponding \texttt{.log} files.

\section{The lower bound}\label{sec:lower}

Throughout this section $p\in(0,1)$, $q=1-p$, and $\beta$ denotes the product Bernoulli
measure with parameter $1-p$ (on any finite index set).

\subsection{The two-layer lattice}
Let $L$ have vertex set $\Z^2\times\{0,1\}$; call $(v,1)$ and $(v,0)$ the upper and lower vertex
of the column $v$. For an edge $\{v,w\}$ of $S$, let $\min$ be the endpoint with the smaller
coordinate sum and $\max$ the other. The edges of $L$ are the vertical edges $(v,0)(v,1)$, and,
for every edge $\{v,w\}$ of $S$, the three edges
\[
(\min,1)(\max,1),\qquad (\min,0)(\max,0),\qquad (\min,1)(\max,0).
\]

\begin{lemma}\label{lem:embed}
$p_c(L)\ge p_c(S^*)$.
\end{lemma}

\begin{proof}
Let $\varphi(x_1,x_2,x_3)=(x_1-x_2,\;x_1+x_2+x_3)$ for $(x_1,x_2)\in\Z^2$, $x_3\in\{0,1\}$.
It is a bijection onto $\Z^2$: given $(a,b)$, necessarily $x_3\equiv b-a \pmod 2$, and then
$x_1+x_2=b-x_3$ and $x_1-x_2=a$ have the same parity. Edges of $L$ are mapped to edges of $S^*$:
in-layer edges along $e_1$ and $e_2$ become steps $(1,1)$ and $(-1,1)$; vertical edges become
$(0,1)$; the edge $(\min,1)(\max,0)$ becomes $(1,0)$ if $\max=\min+e_1$ and $(-1,0)$ if
$\max=\min+e_2$. So $L$ is isomorphic to a subgraph of $S^*$ with the same vertex set. With the
same vertex states, every open path of $L$ is mapped to an open path of $S^*$.
\end{proof}

\begin{lemma}\label{lem:zero}
If $\theta_S(1-p)>0$ implies that $L$ has an infinite open cluster with positive probability at
parameter $p$, then $p_c(S)\ge 1-p$.
\end{lemma}

\begin{proof}
If $\theta_S(1-p)=0$ then $p_c(S)\ge 1-p$ by definition. Otherwise $L$ percolates at $p$, so
$p\ge p_c(L)\ge p_c(S^*)$ by Lemma~\ref{lem:embed}, and (F1) gives $p_c(S)\ge 1-p_c(S^*)\ge 1-p$.
\end{proof}

\subsection{The growth process}
Let $\varepsilon(v)=(u(v),l(v))\in\{0,1\}^2$ record whether the upper and lower vertices of the
column $v$ are open. The $\varepsilon(v)$ are independent with law $\pi$,
$\pi(ab)=p^{a+b}q^{2-a-b}$. We write states as $00,01,10,11$, the first digit being $u$. For an
edge $e=\{v,w\}$ of $S$ put
\[
\eta(e)=u(\min)u(\max)\ \vee\ l(\min)l(\max)\ \vee\ u(\min)l(\max),
\]
so that $\eta(e)=1$ if and only if some open vertex of the column $\min$ is adjacent in $L$ to
some open vertex of the column $\max$.

The process assigns values $\xi(v)\in\{0,1\}$ to vertices of $\Z^2$ step by step. At step $0$,
$\xi(O)=1$ if and only if $\varepsilon(O)\ne 00$. A vertex $v$ with $\xi(v)=1$ is a
\emph{candidate} if some neighbour of $v$ has no value yet. At each later step a candidate $b$ is
selected by a rule depending only on the values revealed so far. Its neighbours without a value
become its \emph{children}, and each child $w$ receives $\xi(w)=\eta(\{b,w\})$. The process stops
when there is no candidate. The edges from vertices to their children form a tree $T$ rooted at
$O$; the \emph{depth} of a vertex is its distance to $O$ in $T$. A selected vertex has no unvalued
neighbour afterwards, so it is selected only once.

\emph{Slots.} A child $w$ of $b$ is a \emph{P-child} if $w$ is the max endpoint of $\{b,w\}$, and
an \emph{M-child} otherwise. The four neighbours of $v$ are $v\pm e_1$, $v\pm e_2$: two would be
P-children of $v$ and two M-children. So a non-root vertex that is a P-child of its parent has
slots $(P,P,M)$, an M-child has slots $(P,M,M)$, and $O$ has slots $(P,P,M,M)$. For a non-root
vertex we call the slot type opposite to its own type the \emph{minority} type.

\emph{The rule.} We use the following selection rule: select a candidate of minimal depth; among
these, one whose parent was selected earliest; among children of the same parent, a minority
child before the majority children; between two majority children, the one first in the fixed
order $e_1,e_2,-e_1,-e_2$ of the directions from the parent. A vertex stops being a candidate only when it is selected or
when all its neighbours have values, and it never becomes a candidate again. The depths of the
selected vertices form a nondecreasing sequence: a selection creates candidates of depth one more
than the selected vertex, and all other candidates have depth at least that of the selected
vertex.

\begin{lemma}\label{lem:coupling}
Say that a law $\mu$ on $\{0,1\}^k$ dominates $\beta$ if $\mu(A)\ge\beta(A)$ for every up-set
$A$. Assume that (i) $1-q^2\ge 1-p$; (ii) given $\xi(O)=1$, the law of the values of the four children
of $O$ dominates $\beta$; (iii) at every later step and for every possible history, the
conditional law of the values given to the children dominates $\beta$. Then
$\theta_S(1-p)>0$ implies that $L$ percolates with positive probability at $p$, and hence
$p_c(S)\ge 1-p$.
\end{lemma}

\begin{proof}
Let $(U_t)_{t\ge0}$ be independent uniform variables and $(Y(v))_{v\in\Z^2}$ independent
$\Ber(1-p)$ variables, all independent of $\varepsilon$. Let $\mathcal G_{t}$ be the
$\sigma$-field generated by the values revealed up to step $t$ and by $U_0,\dots,U_t$. At step
$t$ the set of new children $C_t$ is $\mathcal G_{t-1}$-measurable, and, since the $U$'s are
independent of $\varepsilon$, the conditional law $\nu_t$ of $\xi|_{C_t}$ given
$\mathcal G_{t-1}$ is the one in (ii) or (iii). By Lemma~\ref{lem:strassen} below there is a
kernel $K_t$ with $\sum_x\nu_t(x)K_t(x,\cdot)=\beta$ and $K_t(x,z)>0\Rightarrow z\le x$. Using
$U_t$ we draw $\zeta|_{C_t}$ from $K_t(\xi|_{C_t},\cdot)$; at step $0$ we draw $\zeta(O)\le\xi(O)$
with $\zeta(O)\sim\Ber(1-p)$, which is possible by (i). Vertices that never receive a value get
$\zeta(v)=Y(v)$. Then $\zeta\le\xi$ on every valued vertex, and given $\mathcal G_{t-1}$ the
vector $\zeta|_{C_t}$ has law $\beta$.

\emph{$\zeta$ is i.i.d.\ $\Ber(1-p)$.} Let $\zeta^{(m)}$ equal $\zeta$ on vertices valued at
steps $\le m$, and $Y$ elsewhere. Passing from $\zeta^{(m-1)}$ to $\zeta^{(m)}$ replaces $Y|_{C_m}$
by $\zeta|_{C_m}$. Given $\mathcal G_{m-1}$, both vectors have law $\beta$, and both are
independent of $Y$ off $C_m$. Since $C_m$ is $\mathcal G_{m-1}$-measurable, $\zeta^{(m)}$ and
$\zeta^{(m-1)}$ have the same law. By induction every $\zeta^{(m)}$ has the law of $Y$. As
$m\to\infty$, $\zeta^{(m)}\to\zeta$ pointwise, so $\zeta$ has the law of $Y$.

\emph{Comparison.} If the process stops, the set $V_1$ of valued vertices with $\xi=1$ is finite
and all neighbours of $V_1$ are valued. A $\zeta$-open path from $O$ starts in $V_1$, because
$\zeta(O)\le\xi(O)$. Each further vertex is a neighbour of $V_1$, hence valued, and has
$\xi\ge\zeta=1$, so it is again in $V_1$. Hence the $\zeta$-cluster of $O$ is finite. If the
process never stops, infinitely many distinct vertices are selected, all with $\xi=1$. By
induction along $T$, every open vertex of a column $v$ with $\xi(v)=1$ is joined in $L$ by an
open path to an open vertex of the column $O$. The open vertices of one column are adjacent, and
$\eta=1$ on each tree edge with value $1$. So $L$ has an infinite open cluster. Since $\zeta$ is
site percolation on $S$ with density $1-p$, $\theta_S(1-p)>0$ forces the process to survive with
positive probability. Lemma~\ref{lem:zero} concludes.
\end{proof}

\begin{lemma}[finite Strassen theorem]\label{lem:strassen}
Let $(P,\le)$ be a finite poset and $\mu,\nu$ probability measures on $P$ with
$\mu(A)\ge\nu(A)$ for every up-set $A$. Then there is a probability measure $\Gamma$ on
$P\times P$ with marginals $\nu$ and $\mu$, supported on $\{(x,y):x\le y\}$.
\end{lemma}

\begin{proof}
Consider the network with arcs $s\to x$ of capacity $\nu(x)$, $x\to y'$ of infinite capacity for
$x\le y$, and $y'\to t$ of capacity $\mu(y)$, where $y'$ is a copy of $y$. A cut of finite
capacity is determined by the set $A$ of $x$ kept on the side of $s$. It must then cut all
$y'\to t$ with $y\in{\uparrow}A$, so its capacity is at least
$\nu(P\setminus A)+\mu({\uparrow}A)\ge \nu(P\setminus A)+\nu({\uparrow}A)\ge 1$. By the max-flow
min-cut theorem there is a flow of value $1$, and its values on the arcs $x\to y'$ define
$\Gamma$.
\end{proof}

\subsection{The posterior}
Fix a step at which $b\ne O$ is selected, and let $c$ be its parent. The history fixes $T$ and the
values $x_e=\eta(e)$ on its edges. An unvalued vertex is an endpoint of no tree edge. Hence, given
the history, the variables $\varepsilon$ of unvalued vertices are still i.i.d.\ with law $\pi$ and
independent of the rest. The law of $(\varepsilon(v))_{v\text{ valued}}$ is proportional to
\begin{equation}\label{eq:post}
\mathbf 1[\varepsilon(O)\ne 00]\prod_{v}\pi(\varepsilon(v))\prod_{e\in T}\mathbf 1[\eta(e)=x_e],
\end{equation}
because the history occurs exactly when the revealed values are the observed ones (the
selection rule is a function of them). When $b$ is selected its only tree neighbour is $c$.

Since $T$ is a tree, \eqref{eq:post} is computed by messages. For a tree edge $\{x,y\}$ let
$m_{y\to x}(\gamma)$, for $\gamma\in\{0,1\}^2$, be the total weight of the branch of $T$ at $y$
(the component of $T\setminus\{x,y\}$ containing $y$), together with the factor of the edge
$\{x,y\}$, when $\varepsilon(x)=\gamma$. For a vertex $x$ and a tree neighbour $y$ let
$\mu_x^{(y)}$ be the \emph{cavity law} of $\varepsilon(x)$: proportional to $\pi$ times the
messages into $x$ from all tree neighbours except $y$, times $\mathbf 1[\gamma\ne00]$ if $x=O$.
Then the posterior of $\varepsilon(b)$ is proportional to
$w(\delta)=\pi(\delta)\sum_\gamma \mu_c^{(b)}(\gamma)\,\mathbf 1[\eta=1 \text{ on }\{c,b\}]$ (with
$\varepsilon(c)=\gamma$, $\varepsilon(b)=\delta$), and
the children of $b$ have independent values given $\varepsilon(b)$.

The cavity laws give no mass to $00$: for $x\ne O$ the message from the parent of $x$ vanishes at
$00$, since $\eta=1$ needs an open vertex in each column. A direct case check from the definition of
$\eta$ gives the following lemma, where $\lambda$ and $\upsilon$ denote the probabilities that
$l(\cdot)=1$ and $u(\cdot)=1$ under the indicated laws. Explicitly, $\eta=0$ if one of the two
columns is $00$; otherwise $\eta=l(\max)$ if $\varepsilon(\min)=01$, and $\eta=1$ if
$\varepsilon(\min)\in\{10,11\}$.

\begin{lemma}\label{lem:msg}
Let $y$ be a child of $x$ in $T$, and normalise messages by their value at $11$.
\begin{enumerate}
\item If $y$ is a P-child, then $m_{y\to x}(10)=m_{y\to x}(11)$, and the quotient
$m_{y\to x}(01)/m_{y\to x}(11)$ equals $1/q$ if $\eta(\{x,y\})=0$, and $\lambda_y$ if $\eta(\{x,y\})=1$, where $\lambda_y$ is
computed from the law of $\varepsilon(y)$ proportional to
$\pi(\cdot)\mathbf 1[\cdot\ne00]\prod_z m_{z\to y}$ over the children $z$ of $y$.
\item If $y$ is an M-child, the same holds with $01$ and $10$ exchanged and $\lambda_y$ replaced
by $\upsilon_y$.
\item The message from $x$ to $y$ satisfies the following. If $y$ is a P-child, then
$m_{x\to y}(01)=m_{x\to y}(11)$ and $m_{x\to y}(10)/m_{x\to y}(11)=\upsilon$ computed under $\mu_x^{(y)}$; if $y$ is an M-child,
$m_{x\to y}(10)=m_{x\to y}(11)$ and $m_{x\to y}(01)/m_{x\to y}(11)=\lambda$ computed under
$\mu_x^{(y)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $y$ is a P-child, then with $\varepsilon(x)=\gamma$ and $\varepsilon(y)=\delta$ we have
$\eta=\mathbf 1[\delta\ne00]$ for $\gamma\in\{10,11\}$ and $\eta=l(\delta)$ for $\gamma=01$.
Summing $\pi(\delta)$ against these gives (1): for $\eta=0$ the values are $q^2,q^2$ at
$10,11$ and $q$ at $01$, and for $\eta=1$ the ratio is
$\sum_{l(\delta)=1}/\sum_{\delta\ne00}$ of the weights of $\varepsilon(y)$. As a function of
$\delta$ with $\gamma$ summed out, $\eta=u(\gamma)$ for $\delta=10$ and $\eta=\mathbf
1[\gamma\ne00]$ for $\delta\in\{01,11\}$, which gives (3). The M-case is the mirror image: if $y$
is an M-child, $\eta=\mathbf 1[\delta\ne 00]$ for $\gamma\in\{01,11\}$ and $\eta=u(\delta)$ for
$\gamma=10$.
\end{proof}

\emph{Reduction to one scalar.} Put $\kappa=q/p=\pi(01)/\pi(11)=\pi(10)/\pi(11)$ and
\[
f_l(X,Y)=\frac{X+1}{X+Y+1},\qquad f_u(X,Y)=\frac{Y+1}{X+Y+1}=f_l(Y,X).
\]
For a law with weights $w$ on $\{01,10,11\}$, $X=w(01)/w(11)$ and $Y=w(10)/w(11)$, the
probability of $l=1$ is $f_l(X,Y)$ and that of $u=1$ is $f_u(X,Y)$. The function $f_l$ is
nondecreasing in $X$ and nonincreasing in $Y$. For a child $y$ of $x$ call the non-trivial ratio
of Lemma~\ref{lem:msg}(1)--(2) the \emph{ratio} $r_y$ of $y$. If $y$ has $\eta=1$, two slots of
the same type as $y$ and one of the other type, then by Lemma~\ref{lem:msg}
\begin{equation}\label{eq:rec}
r_y=f_l(\kappa\, r_1r_2,\ \kappa\, r_3),
\end{equation}
where $r_1,r_2$ are the ratios of the children of $y$ in the two same-type slots and $r_3$ that of
the other slot, an empty slot counting as ratio $1$. (For an M-child, $\upsilon_y=f_u(\kappa
r_3,\kappa r_1r_2)=f_l(\kappa r_1r_2,\kappa r_3)$.) An unselected child with $\eta=1$ has ratio
$f_l(\kappa,\kappa)=1/(1+q)$, and a child with $\eta=0$ has ratio $1/q$.

Let $R_0=[1/(1+q),\,1/q]$, which contains $1$, and for $k\ge1$ let $R_k$ be the smallest interval
containing $R_0$ and $f_l(\kappa R_{k-1}^2,\kappa R_{k-1})$. If $R_{k-1}=[a,b]$, its endpoints
are $\min(\inf R_0,\ f_l(\kappa a^2,\kappa b))$ and $\max(\sup R_0,\ f_l(\kappa b^2,\kappa a))$. The $R_k$ increase with $k$.

\begin{lemma}\label{lem:Rk}
If every selected vertex in the branch at a child $y$ has depth less than $\mathrm{depth}(y)+k$,
then $r_y\in R_k$.
\end{lemma}

\begin{proof}
Induction on $k$. If $y$ is unselected (in particular if $k=0$), then $r_y=1/q$ when
$\eta(\{x,y\})=0$ and $r_y=1/(1+q)$ otherwise, so $r_y\in R_0\subseteq R_k$. If $y$ is selected
and $k\ge1$, its children $z$ have depth $\mathrm{depth}(y)+1$ and all selected vertices in their
branches have depth less than $\mathrm{depth}(z)+(k-1)$, so their ratios lie in $R_{k-1}$ by
induction; an empty slot has ratio $1\in R_0\subseteq R_{k-1}$. By \eqref{eq:rec} and the
monotonicity of $f_l$, $r_y\in f_l(\kappa R_{k-1}^2,\kappa R_{k-1})\subseteq R_k$. The inclusions
$R_0\subseteq R_1\subseteq\cdots$ follow by induction from $R_0\subseteq R_1$ and the
monotonicity of $f_l$.
\end{proof}

\emph{The path scalar.} For a vertex $x$ and its child $y$ on the path from $O$ to $b$, let
$\psi_x$ be the ratio $\upsilon$ (if $y$ is a P-child) or $\lambda$ (if $y$ is an M-child) of
Lemma~\ref{lem:msg}(3), computed under $\mu_x^{(y)}$. Let $x_0=O,x_1,\dots,x_{n-1}=c,x_n=b$ be the
path. If $x_{i}$ (with $i\ge1$) has the same type as $x_{i+1}$, its remaining slots are one slot of
its own type and one of the other type, and
\begin{equation}\label{eq:A}
\psi_{x_i}=f_u(\kappa r,\ \kappa r'\psi_{x_{i-1}}),
\end{equation}
where $r$ is the ratio of the same-type sibling of $x_{i+1}$ and $r'$ that of the other one. If
$x_{i+1}$ has the minority type of $x_i$, the two remaining slots are of the majority type, and
\begin{equation}\label{eq:B}
\psi_{x_i}=f_u(\kappa\psi_{x_{i-1}},\ \kappa r r').
\end{equation}
At the root, $\psi_O=f_u(\kappa r,\kappa r'r'')$, where $r$ is the ratio of the other
P-child of $O$ and $r',r''$ those of its two M-children.
These formulas are written for $x_{i+1}$ a P-child; for an M-child, exchange $01$ and $10$
throughout, which leaves the formulas unchanged. Similarly, the posterior of $\varepsilon(b)$ is
proportional to
\begin{equation}\label{eq:rho}
\rho_\psi(01)=q,\quad\rho_\psi(10)=q\psi,\quad\rho_\psi(11)=p\qquad(\psi=\psi_c)
\end{equation}
if $b$ is a P-child, with $01$ and $10$ exchanged if $b$ is an M-child.

\emph{Use of the order.} When $b$ (of depth $n$) is selected, no vertex of depth $>n$ has been
selected, since depths of selected vertices are nondecreasing. So a sibling of $x_{i+1}$ (depth
$i+1$) has selected descendants only down to depth $n$, and its ratio lies in $R_{n-i}$ by
Lemma~\ref{lem:Rk}. For $i=n-1$ this is $R_1$. In case \eqref{eq:B} at $i=n-1$, $b$ is the
minority child of $c$. It has been a candidate since it received its value, because candidacy is
never regained. So the rule selects it before its two siblings, which are of majority type, and
their ratios lie in $R_0$.

Let $\Psi$ be the interval obtained by the following interval computation. For each $n\le N+1$,
start at the root with the siblings in $R_n$. Then apply, for $j=n-1,\dots,1$, the worse of
\eqref{eq:A} and \eqref{eq:B} with siblings in $R_j$. For $j=1$, use $R_1$ in \eqref{eq:A} and
$R_0$ in \eqref{eq:B}. For depths $n\ge N+2$, start instead at the vertex of depth $n-N-1$ with
the trivial interval $[0,1]$ and apply the same $N$ steps $j=N,\dots,1$. Take the hull over all
cases. All bounds are rounded outward. By monotonicity of $f_u$, $\psi_c\in\Psi$ at every
step.

\subsection{The finite check}
For a P-type $b$ the children occupy slots $(P,P,M)$. Given $\varepsilon(b)=\delta$ they are
independent, and the probability that a child gets value $1$ is
\[
\begin{aligned}
&\text{P-slot:}\quad s_P(01)=p,\quad s_P(10)=s_P(11)=1-q^2,\\
&\text{M-slot:}\quad s_M(10)=p,\quad s_M(01)=s_M(11)=1-q^2.
\end{aligned}
\]
Neighbours of $b$ that already have a value are replaced by imaginary children with fresh
$\varepsilon$. The law of the real children is a marginal of the three-slot law, and marginals
preserve stochastic domination. Let $\nu_\psi$ be the mixture over $\delta\sim\rho_\psi$ of the
product laws on $\{0,1\}^3$. Condition (iii) of Lemma~\ref{lem:coupling} holds if
\[
M_A(\psi):=\nu_\psi(A)-\beta(A)\ge0
\]
for every $\psi\in\Psi$ and every up-set $A$ of $\{0,1\}^3$. There are $18$ nontrivial ones. The
unnormalised form $\sum_\delta\rho_\psi(\delta)(\nu_\delta(A)-\beta(A))$ is affine in $\psi$. So it
suffices to check the two endpoints of $\Psi$. M-type vertices give the same conditions after
exchanging $01\leftrightarrow10$ and $P\leftrightarrow M$. For the root, the posterior of
$\varepsilon(O)$ given $\xi(O)=1$ is $\pi$ restricted to $\{01,10,11\}$, the slots are
$(P,P,M,M)$, and the $166$ nontrivial up-sets of $\{0,1\}^4$ are checked.

\begin{proposition}\label{prop:lowercheck}
Let $p_0=443079/10^6$ and $N=60$. In exact rational arithmetic, with outward rounding to the grid
$10^{-40}$, the computation above gives $\Psi\subseteq[0.3414794,0.922660]$. Moreover:
$\min_A M_A(\psi)\ge 5.01\cdot10^{-8}$ at both endpoints of $\Psi$; the root margin is at least
$0.01456$; and $1-q^2-(1-p_0)\ge 0.1329$. The tail computation for depths $n\ge N+2$ gives the same
interval as the depths $n\le N+1$ to $15$ digits.
\end{proposition}

This is printed by the lower-bound program, which also certifies
$p=11077/25000$ (bound $0.55692$) with margin $1.997\cdot10^{-6}$. Lemma~\ref{lem:coupling}
then gives $p_c\ge 1-p_0=0.556921$.

The certified interval for the ratios is $R_{61}\subseteq[0.335962,1.795587]$ at $p_0$. By
bisection, the method with this order works up to $1-p=0.5569210257$.

\begin{remark}[fixed order]\label{rem:fixed}
If the order is not used, i.e.\ every $R_j$ is replaced by $R_{N+1}$, the threshold of the same
computation is $1-p=0.5567880904\ldots$. This agrees with the limit $0.556788090$ reported in
\cite{As26}. Ashton propagates cones of messages along a fixed total order, while we use a scalar
recursion; the two numbers agree to ten digits. We do not claim that $0.556788\ldots$ is a limit
for every analysis with a fixed order. In the program this
version serves only as a self-test, at $p=0.4433$; it is not used in the proof.
\end{remark}

\section{The upper bound}\label{sec:upper}

\subsection{Lattices}
For a face $[i,i+1]\times[j,j+1]$ of $\Z^2$ we say ``add its diagonals'' for adding both edges
$(i,j)(i+1,j+1)$ and $(i+1,j)(i,j+1)$. Let
\begin{itemize}
\item $\LG$: add the diagonals of all faces with $i\equiv j\pmod 2$;
\item $H$: add the diagonals of all faces with $i$ and $j$ odd;
\item $S$: the square lattice.
\end{itemize}
Then $S\subset H\subset\LG$.

\begin{lemma}\label{lem:LG}
$\LG$ is isomorphic to the line graph of $\Z^2$. Hence $p_c(\LG)=1/2$.
\end{lemma}

\begin{proof}
Map the midpoint $(a,b)$ of an edge of $\Z^2$ to $(a+b-\tfrac12,\ b-a+\tfrac12)$. The midpoints
$(x+\tfrac12,y)$ go to the points $(x+y,y-x)$ with even coordinate sum, and $(x,y+\tfrac12)$ to
$(x+y,y-x+1)$ with odd coordinate sum. Two perpendicular edges sharing an endpoint become
nearest neighbours. The four edges at a vertex $(x,y)$ become the corners of the face with lower
left corner $(x+y-1,y-x)$. The two collinear pairs among them become its diagonals. These faces
are those with $i\not\equiv j\pmod 2$, and a translation by $e_1$ gives $\LG$. Site percolation on
a line graph is bond percolation on the original graph, so (F2) gives $p_c(\LG)=1/2$.
\end{proof}

\subsection{Regions and ghost partitions}
Let $G$ be one of these lattices and $\mathcal R$ a tiling of $\Z^2$ by translates
$z+B+4\Z^2$ of the box $B=\{0,1,2,3\}^2$. A \emph{crossing edge} is an edge of $G$ whose endpoints
lie in different tiles. A \emph{ghost} of a tile $R$ is a pair $(v,e)$ with $v\in R$ and $e$ a
crossing edge at $v$. Given the states in $R$, the \emph{ghost partition} $\Pi_R$ of the ghosts
of $R$ puts $(v,e)$ and $(v',e')$ in the same block if $v$ and $v'$ are open and joined by an open
path using edges of $G$ inside $R$. Ghosts at closed vertices are singletons. The partitions of
different tiles are independent. We order partitions by refinement: $\pi\le\pi'$ if every block of
$\pi$ is contained in a block of $\pi'$.

Given partitions $\pi=(\pi_R)$, let $\mathcal A(\pi)$ be the graph whose vertices are the blocks of
all tiles, with an edge between the block of $(v,e)$ and the block of $(w,e)$ for every crossing
edge $e=\{v,w\}$.

\begin{lemma}\label{lem:ghost}
$G$ has an infinite open cluster if and only if $\mathcal A(\Pi)$ has an infinite connected
component.
\end{lemma}

\begin{proof}
If $K$ is an infinite open cluster, take an infinite self-avoiding open path in $K$. It leaves every
finite tile, so it splits into finite segments inside tiles joined by crossing edges. Entry and
exit ghosts of a segment are in one block, so the path gives an infinite walk in
$\mathcal A(\Pi)$ through blocks of infinitely many tiles. Conversely, $\mathcal A(\Pi)$ is locally
finite, so an infinite component contains an infinite simple path $B_0,B_1,\dots$, the edge
$B_iB_{i+1}$ coming from a crossing edge $e_i=\{v_i,w_i\}$ with $(v_i,e_i)\in B_i$ and
$(w_i,e_i)\in B_{i+1}$. For $i\ge1$ the ghosts $(w_{i-1},e_{i-1})$ and $(v_i,e_i)$ of $B_i$ are
distinct, since the path is simple. So both vertices are open and joined inside their tile. Then
every $e_i$ with $i\ge1$ joins two open vertices, and $w_1,v_2,w_2,v_3,\dots$ lie in one open
cluster. Since the path is simple and each tile has finitely many blocks, it visits infinitely many
tiles, so this cluster is infinite.
\end{proof}

\begin{lemma}\label{lem:subst}
Let $G,G'$ be two of the lattices, with the same tiling and the same crossing edges. Suppose the
law of $\Pi_R$ for $G'$ at $p'$ dominates that for $G$ at $p$ in the refinement order, for every
tile $R$. If $G$ percolates at $p$, then $G'$ percolates at $p'$.
\end{lemma}

\begin{proof}
For each tile take a coupling $(\Pi_R,\Pi'_R)$ with $\Pi_R\le\Pi'_R$, independently over tiles.
The ghost sets and the edges of $\mathcal A$ are the same for $G$ and $G'$. Coarsening only merges
blocks within tiles, so an infinite component of $\mathcal A(\Pi)$, which meets infinitely many
tiles, is mapped into an infinite component of $\mathcal A(\Pi')$. Lemma~\ref{lem:ghost} applies to
both lattices, since $\Pi$ and $\Pi'$ have the laws of the ghost-partition fields.
\end{proof}

The tile laws are the same for all tiles. The two stages are:
\begin{itemize}
\item \emph{Stage 1}: tiles $B+4\Z^2$, $G=\LG$ at $p=0.50001$, $G'=H$ at $p'=0.5755$. A face
meeting two tiles has $i\equiv3$ or $j\equiv 3\pmod 4$. In $\LG$ it has diagonals only if $i\equiv
j\pmod 2$, i.e.\ if $i,j$ are both odd, which is exactly the condition in $H$. So the crossing edges
coincide. The extra diagonals of $\LG$ (faces with $i,j$ even) lie inside tiles.
\item \emph{Stage 2}: tiles $(1,1)+B+4\Z^2$, $G=H$ at $p=0.5755$, $G'=S$ at $p'=0.6463$. A face
meeting two tiles has $i\equiv0$ or $j\equiv0\pmod 4$, so it has no diagonal in $H$. The crossing
edges are the nearest-neighbour ones in both lattices.
\end{itemize}

\subsection{Symmetry and the certificate}
The dihedral group $D_4$ of the box acts on the ghosts of a tile, and in both stages it preserves
the edges inside the tile and the crossing edges. So the partition laws are $D_4$-invariant (the
program also checks this exactly). Let $\mathcal O$ and $\mathcal O'$ be the orbits of partitions
for $G$ and $G'$, with masses $\nu(\mathcal O)$ and $\mu(\mathcal O')$.

\begin{lemma}\label{lem:sym}
Suppose that there is a transport plan $f(\mathcal O,\mathcal O')\ge0$ with marginals $\nu$ and
$\mu$, such that $f(\mathcal O,\mathcal O')>0$ only if $x_0\le y_0$ for some $x_0\in\mathcal O$,
$y_0\in\mathcal O'$. Then the law of $\Pi'_R$ dominates that of $\Pi_R$.
\end{lemma}

\begin{proof}
For each such pair of orbits with $f>0$, spread $f(\mathcal O,\mathcal O')$ uniformly over the
pairs $(gx_0,gy_0)$, $g\in D_4$. These pairs are comparable, since $g$ preserves refinement. The
point $x\in\mathcal O$ receives $f\cdot|\mathrm{Stab}(x_0)|/|D_4|=f/|\mathcal O|$, and similarly
for $\mathcal O'$. By invariance, the laws are uniform on each orbit, so the marginals are the two
partition laws.
\end{proof}

The program computes the partition laws as integer polynomials in $p$, by enumerating the
$2^{16}$ states of a tile with union-find. It evaluates them exactly at the rational parameters,
reduces to orbits, and joins two orbits by an arc when some element of the second is coarser than a
fixed element of the first. It then computes an integer maximum flow (Dinic's algorithm) with
capacities equal to the scaled masses.

\begin{proposition}\label{prop:uppercheck}
In exact integer arithmetic:
\begin{enumerate}
\item Stage 1: $13823$ partitions for $H$ and $16977$ for $\LG$, in $1851$ and $2265$ orbits,
with $300547$ comparability arcs. The maximum flow equals the total mass.
\item Stage 2: $8051$ partitions for $S$ and $12061$ for $H$, in $1105$ and $1625$ orbits, with
$135731$ arcs. The maximum flow equals the total mass.
\end{enumerate}
\end{proposition}

By Lemmas~\ref{lem:sym} and~\ref{lem:subst}, $\LG$ percolates at $0.50001>1/2$ (Lemma~\ref{lem:LG}),
hence $H$ percolates at $0.5755$, hence $S$ percolates at $0.6463$. So $p_c\le 0.6463$. Both flows
were also recomputed with the maximum-flow routine of the \texttt{networkx} library (version
3.7), with the same result.

\emph{Self-test.} With $2\times2$ tiles $(1,1)+\{0,1\}^2+2\Z^2$, the domination of $H$ at
$0.586668$ by $S$ holds at $0.6795$ and fails at $0.6794$. This run is only a regression test of
the program; it does not prove anything about \cite{Wi95}, whose chain we could not check.

\emph{Sharpness.} Stage~2 fails with $S$ at $0.6462$ (deficit about $6\cdot10^{-5}$ of the total
mass), while stage~1 still holds with $H$ at $0.5754$. So on the grid $10^{-4}$, $0.6463$ is the
best value of this chain with $4\times4$ tiles.

\subsection*{Running the programs}
On our machine the lower-bound program runs in under one second, and the upper-bound program in
$15$ to $25$ seconds with about $110$ MB of memory. Both print \texttt{CERTIFIE} on success.

\subsection*{Acknowledgement}
Technical assistance: Claude (Anthropic).

\end{document}